\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.14in,top=1.02in,bottom=1.06in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,pdfauthor={Sayed Barez},pdftitle={The Colliot-Thelene--Raskind--Spiess conjecture over p-adic fields}]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}{Proposition}
\newtheorem{lemma}[proposition]{Lemma}

\newcommand{\CH}{\mathrm{CH}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Alb}{\operatorname{Alb}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\OO}{\mathcal O}

\newcommand{\XX}{\mathcal X}
\newcommand{\PP}{\mathbf P}
\newcommand{\FF}{\mathbf F}
\newcommand{\ZZ}{\mathbf Z}
\newcommand{\QQ}{\mathbf Q}

\title{\vspace{-1.1cm}\bfseries The Colliot-Th\'el\`ene--Raskind--Spiess conjecture\\ over \(p\)-adic fields}
\author{Sayed Barez}
\date{}
\begin{document}
\maketitle
\vspace{-1.5em}
\begin{abstract}
Let $K$ be a finite extension of $\mathbb Q_p$ and let $X/K$ be smooth, projective and geometrically integral. We prove the Colliot-Th\'el\`ene--Raskind--Spiess conjecture in every dimension. The kernel of the Albanese map on degree-zero cycles modulo rational equivalence is the direct sum of a finite group and a divisible group. We also prove that the Chow group of zero-cycles is generated by closed points of bounded degree, with a bound uniform over finite unramified extensions of $K$. The surface argument uses interpolation on Jacobians and two pencils of curves. In higher dimensions we use the arithmetic resolution theorem over $\mathbb Z$ to obtain finitely many regular charts. A finite projection bounds the degrees needed to move divisors on singular arithmetic surfaces. We also prove divisibility results at odd primes and give two counterexamples over $\mathbb Q_2$ to the predictions of Gazaki and Hiranouchi.
\end{abstract}

\section*{Introduction}

Let \(K\) be a finite extension of \(\QQ_p\), with valuation ring \(R\), uniformizer \(\pi\) and residue field \(k=\FF_q\). For a smooth projective geometrically integral variety \(X/K\) put
\[
 M(X)=\CH_0(X)^0,\qquad
 T(X)=\ker\bigl(M(X)\xrightarrow{\operatorname{alb}}\Alb_X(K)\bigr).
\]
All Chow groups have integral coefficients. The superscript \(0\) denotes degree zero. Let \(D(X)\) be the maximal divisible subgroup of \(T(X)\).

Colliot-Th\'el\`ene \cite[\S1.4]{CT} and Raskind--Spiess \cite[Conjecture~3.5.4]{RS} predict that \(T(X)/D(X)\) is finite. We follow the formulation of Gazaki and Rathore \cite[Conjecture~1.1]{GR}. We prove this decomposition and a uniform generation theorem.

\begin{theorem}[Colliot-Th\'el\`ene--Raskind--Spiess]\label{thm:main}
For every smooth projective geometrically integral variety \(X/K\) of arbitrary dimension there is a decomposition of abelian groups
\[
                     T(X)\simeq D(X)\oplus F_X,\qquad F_X\ \text{finite}.
\]
There is no restriction on \(p\), on the ramification of \(K\), on the reduction of \(X\), or on the existence of a \(K\)-rational point.
\end{theorem}

\begin{theorem}[Uniform generation]\label{thm:degree}
There is an integer \(b_X\) such that for every finite unramified extension \(K'/K\),
\[
 \CH_0(X_{K'})=\big\langle[P]\mid P\in X_{K'}\text{ closed},\
                            [\kappa(P):K']\le b_X\big\rangle .
\]
The bound concerns the individual points. The coefficients are arbitrary integers.
\end{theorem}

\begin{theorem}[Finite coefficients]\label{thm:mod}
For every positive integer \(m\), the group \(\CH_0(X)/m\) is finite.
\end{theorem}

\paragraph{Dependence on arithmetic resolution.}
For the passage to every dimension we invoke a theorem of the Resolution project \cite{Wstatement,Wproof}. An integral affine scheme of finite type over \(\ZZ\) has a proper birational resolution by a regular integral scheme. We state this input precisely in Section~\ref{sec:charts}. We use it to lift points with their original residue fields to regular points on finitely many charts. The charts can have singularities elsewhere. In particular we require neither a projective resolution of a given model over \(R\) nor a normal crossings condition on the special fiber. The decomposition for surfaces and the implication from the existence of these charts to uniform generation do not use this external input.

\paragraph{Earlier results.}
For curves the Albanese kernel is zero. Raskind and Spiess obtained the decomposition for products of curves under reduction hypotheses. Saito and Sato \cite[Corollary~0.4]{SS} proved divisibility of \(M(X)\) at almost all primes. Gazaki and Rathore \cite[Theorem~1.2 and Corollary~1.3]{GR} give a transfer theorem for surfaces and apply it to surfaces dominated by products of curves. By \cite[Theorem~1.5]{GR}, the surface result here also gives the corresponding decomposition for the generalized Albanese kernel on degree-zero Suslin homology of smooth quasi-projective surfaces in their setting.

\begin{theorem}[Divisibility]\label{thm:D}
Let \(K/\QQ_p\) be unramified. For \(p>2\) the equality \(T(X)=pT(X)\) holds if \(X\) is an abelian variety with good reduction or a product of pointed curves whose Jacobians have good reduction. Over \(\QQ_2\) there are products of two pointed elliptic curves violating this equality both in the good reduction case and in the split multiplicative reduction case.
\end{theorem}

\paragraph{Plan of the proof.}
Sections~1--4 treat surfaces. An algebraic linear functional on the rationalized \(p\)-adic completion of \(M(X)\) restricts to a trace of an abelian logarithm on each curve. Interpolation in two transverse families gives joint analyticity near a point. Two pencils recover a rational differential, and curves with prescribed tangents exclude its poles. We pass from elementwise vanishing to finiteness using fixed-order torsion.

Section~5 reduces Theorem~\ref{thm:main} to generation in bounded degree. Sections~6--10 construct the needed relations. A finite projection to projective space lets us cut on the base, so the covering degree stays fixed as the degree of the marked point grows. On the resulting arithmetic surface we move a line bundle first on the normalization of the reduced fiber, then through its nilpotent layers using a fixed set of movable divisors. Section~11 descends the relations from two consecutive unramified degrees and proves Theorems~\ref{thm:main}--\ref{thm:mod}. Sections~12--14 treat divisibility.

\section{Linear tests on zero-cycles}

In Sections 1--3 let \(X\) be a surface. Abbreviate \(M=M(X)\), \(T=T(X)\), \(B=\Alb_X\), and let \(\widehat M_\ell=\varprojlim_j M/\ell^j M\). First suppose \(x\in X(K)\).

\begin{proposition}\label{prop:tests} Let \(\lambda:\widehat M_p[1/p]\to\QQ_p\) be any \(\QQ_p\)-linear map, and let \(l\) be its composite with the canonical map from \(M\). There is an invariant differential \(\beta\) on \(B\) over \(K\) such that, for all \(z\in M\),
\[
       l(z)=\Tr_{K/\QQ_p}\langle\beta,\log_B(\operatorname{alb}z)\rangle .
       \tag{1}
\]
The linear map \(\lambda\) need not be continuous.
\end{proposition}
We prove the assertion with a rational base point. Only the vanishing that it implies for the Albanese kernel will be needed after a finite field extension.

\paragraph{Restriction to a curve.}

For a smooth geometrically integral projective curve \(i:C\hookrightarrow X\) with \(b\in C(K)\), pushforward gives \(J_C(K)=\CH_0(C)^0\to M\). Its map on completions is \(\ZZ_p\)-linear by construction at every finite level. The local logarithm identifies an open subgroup of the points of an abelian variety with an additive lattice, by the inverse function theorem. Its index is finite by compactness. The logarithm extends by multiplying by the index and dividing in the Lie algebra, functorially for homomorphisms. More explicitly, if \(U\) is this open subgroup and \(m\) its index, the maps induced by inclusion and by multiplication by \(m\) compose in each order to multiplication by \(m\). On rationalized completions they are therefore isomorphisms. As \(U\) is a finite free \(\ZZ_p\)-module this identifies the rationalized \(p\)-completion with the Lie algebra over \(K\), viewed over \(\QQ_p\).

Precomposing \(\lambda\) with the resulting map from the rationalized completion of \(J_C(K)\) gives a linear functional on a finite-dimensional \(\QQ_p\)-space. The trace pairing now gives a unique invariant differential \(\eta_C\) on \(J_C\) with
\[
             l(i_*z)=\Tr_{K/\QQ_p}\langle\eta_C,\log_{J_C} z\rangle .       \tag{2}
\]
Write \(\omega_C\) for its Abel pullback to \(C\). This identifies invariant forms with regular differentials \cite[Jacobian Varieties, Proposition~2.2]{Milne} and is independent of \(b\) by translation invariance. Thus the function
\[
                      h(y)=l([y]-[x]),\qquad y\in X(K),
\]
restricts on each curve, after subtraction of its value at \(b\), to the trace of a local primitive of \(\omega_C\) near \(b\).

\paragraph{Uniform logarithms.}

Take two smooth geometrically integral very ample sections through \(x\) transverse there, and divide their equations by a section nonzero at \(x\). This gives \'etale coordinates \((s,t)\) at \(x\). The two families are the pencils obtained by subtracting a scalar multiple of the denominator from each numerator. Both are smooth and geometrically integral near the central parameters by openness. Bertini over the infinite field \(K\) supplies the sections, as detailed in Section~3.

Let \(C_s\) denote the first family, of genus \(g\). On sufficiently small common disks there are \(K\)-analytic functions \(F_i(s,t)\), \(1\le i\le g\), obtained by pairing the logarithm of \([(s,t)]-[(s,0)]\) with a basis of invariant forms on the relative Jacobian. In particular \(F_i(s,0)=0\).

Indeed the Jacobians form an abelian scheme. Use the relative difference map and local \'etale coordinates centered at the identity. In a local basis, integrate the closed invariant forms in the fiber variables by formal radial integration. Division by a positive integer costs at most polynomial growth, so the series converge on smaller common disks. Invariance shows that the difference under addition from the sum has zero differential and zero constant term. The series are therefore the group logarithms on sufficiently small balls. The group law and inverse have linear parts addition and negation. Uniform bounds on the higher coefficients give a common ball subgroup on shrinking the base. The inverse function theorem with parameters gives injectivity there. These arguments work with several base variables as well.

\section{From analytic values to a rational differential}

\paragraph{Joint analyticity by interpolation.}

Fix a \(\QQ_p\)-basis \(e_1,\ldots,e_b\) of \(K\). By (2), for each fixed \(s\), \(h(s,\cdot)\) lies in the \(\QQ_p\)-span of
\[
     1,\qquad \Tr_{K/\QQ_p}(e_j F_i(s,t))\quad(1\le i\le g,\ 1\le j\le b).
     \tag{3}
\]
At \(s=0\) these are linearly independent on every small disk in \(t\). A relation has zero constant by evaluation at zero. Differentiation at \(t\) in every direction \(v\in K\) gives \(\Tr_{K/\QQ_p}(a(t)v)=0\), where \(a(t)\,dt\) is the corresponding linear combination of regular differentials on \(C_0\). The trace pairing gives \(a(t)=0\) on the disk. A regular differential vanishing there vanishes on the integral curve. Abel pullback and the basis property prove independence.

Choose \(1+bg\) values \(t_j\) so the evaluation matrix at \(s=0\) is invertible. This is possible since the evaluation vectors span. The matrix remains invertible for \(s\) near zero. Each function \(s\mapsto h(s,t_j)\) is \(\QQ_p\)-analytic near zero by the second family of curves and (2). Solving the system gives analytic coefficient functions in (3). In particular \(h\) is jointly analytic over \(\QQ_p\).

\paragraph{Selecting the identity embedding.}

Expand \(h-h(x)\) in \(\QQ_p\)-coordinates. Over a normal closure of \(K\), split both variables into independent coordinates \(s_\sigma,t_\sigma\) for the embeddings \(\sigma:K\hookrightarrow\overline{\QQ}_p\), by the isomorphism for scalar extension of a separable field. Retain just the identity pair by setting all other variables to zero. The resulting series \(H(s,t)\) has coefficients in \(K\) by invariance under the group fixing \(K\). Set \(\alpha=dH\).

For every smooth geometrically integral projective \(K\)-curve \(C\) through \(x\) in \(X\) we have
\[
                      \alpha|_{\widehat C_x}=\widehat{\omega_C}_x.         \tag{4}
\]
Indeed in a local parameter \(u\), the substitutions \(s(u),t(u)\) have zero constant term and each conjugate substitution involves only \(u_\sigma\). They commute with retaining the identity pair. Equality (2) on the curve gives a sum of the conjugate normalized primitives. Restriction to the identity variable keeps exactly the original primitive. Equality of analytic functions on an open gives equality of Taylor series. No assertion about the absence of mixed Taylor terms in \(h\) is required.

\paragraph{The first pencil through the point.}

Take sections \(a,b\) of a sufficiently ample line bundle, both zero at \(x\) with independent first jets and with smooth geometrically integral general member \(b-ra=0\). Use a rational trivialization regular and nonvanishing at \(x\). In the formal parameters \(a,b\), write \(\alpha=A\,da+B\,db\). On the generic member the formal restriction, with \(r\) held fixed, is
\[
                 \big(A(a,ra)+r B(a,ra)\big)\,da
                        \in K[r][[a]]\,da .                               \tag{5}
\]

\section{Returning from pencils to all zero-cycles}

On a dense open of the \(r\)-line the family is smooth projective with section \(x\). The relative regular differentials admit a basis there after shrinking, by cohomology and base change. Their expansions in \(a\) have coefficients regular on a common open, using the relative parameter \(a\) at the section. For genus \(g'>0\), the first \(2g'-1\) coefficients determine each differential by the canonical degree \(2g'-2\). Invert a nonzero maximal minor of this jet matrix and use (5) to solve for a linear combination over \(K(r)\). By (4) it agrees to all orders with (5) for every \(K\)-parameter of this open. These parameters are Zariski dense so every coefficient agrees over \(K(r)\). In genus zero the series vanishes by the same density argument.

The total space of the pencil is birational to \(X\), and the generic curve has function field \(K(X)\) viewed over \(K(r)\). The recovered relative differential is \(q_1\,da\) with \(q_1\in K(X)\). Substitution
\[
             \operatorname{Frac}K[[a,b]]\hookrightarrow K(r)((a)),
                          \qquad b\longmapsto ra
\]
is injective by considering the first nonzero homogeneous part. On rational functions it is exactly expansion on the generic curve at the section. Thus \(A+(b/a)B=q_1\) in the formal fraction field.

\paragraph{The second pencil and regularity.}

The rational vector field \(\partial_a+(b/a)\partial_b\) thus contracts \(\alpha\) to a rational function. The coordinate derivations act on \(K(X)\) by separability. Choose another such pencil with ratio having differential independent of \(d(b/a)\) at a point where the latter is regular and nonzero. Smooth \(K\)-points are Zariski dense here by the analytic chart at \(x\). First jets at this second point can be imposed independently of those at \(x\). The two vector fields annihilate their respective ratios and are independent generically. Solving the two linear equations produces a rational 1-form \(\omega\) whose expansion is \(\alpha\). It is regular at \(x\) by faithful flatness of completion applied to the denominator ideals of its coefficients.

If \(\omega\) has a pole of order \(m\) along a prime divisor locally given by \(u\), choose a closed smooth point there, away from other poles, where \(u^m\omega\) is regular and nonzero. Take a tangent line over the residue field transverse to the divisor on which this covector is nonzero. A smooth geometrically integral \(K\)-curve through that point and \(x\) with this tangent would carry a pole. Yet (4) gives agreement with a regular differential at the formal germ at \(x\), hence as rational forms on the entire curve. Therefore there are no divisorial poles. Local freeness and normality give regularity everywhere.

Here and below, Bertini through finite closed sets permits these choices. High twists prescribe first jets at a given finite subscheme and separate jets elsewhere. Apply Bertini off the prescribed points and impose smoothness at the points. For sufficiently high degree, geometric connectedness follows by the ideal sequence, Serre duality and Serre vanishing. A nonrational point carries all its conjugate conditions.

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:tests}]

The Albanese morphism based at \(x\) identifies invariant forms on \(B\) with regular 1-forms on \(X\) in characteristic zero \cite{Milne}. One may also check this after extending to \(\mathbf C\). Choose \(\beta\) pulling back to \(\omega\). By (4) and Abel pullback, \(\eta_C\) is the pullback of \(\beta\) by \(J_C\to B\) for every such curve through \(x\). Formula (2) and functoriality of logarithms prove (1) on its degree-zero cycles. Every given zero-cycle lies on such a curve by Bertini through its closed support and \(x\).
\end{proof}

\section{From the completion to the actual group}

\begin{proposition}[Surfaces]\label{prop:surface}
For a smooth projective geometrically integral surface over \(K\), the quotient \(T(X)/D(X)\) is finite.
\end{proposition}
\begin{proof} Algebraic linear forms separate points. Proposition~\ref{prop:tests} gives vanishing of \(T\) in \(\widehat M_p[1/p]\). For \(\ell\ne p\) each element is again carried by a curve through \(x\). Its Jacobian group has a finite-index open lattice on which multiplication by \(\ell\) is invertible. The \(\ell\)-adic completion of this Jacobian group is killed by that index. Thus every element of \(M\) maps to zero in \(\widehat M_\ell[1/\ell]\) for \(\ell\ne p\).

If \(X\) has no rational point, pass to a finite extension with a point. Restriction preserves Albanese kernels. On completions, transfer after restriction is multiplication by the extension degree, invertible after inverting \(\ell\). Thus for every prime \(\ell\),
\[
                       T\longrightarrow\widehat M_\ell[1/\ell]
                       \quad\text{is zero}.                         \tag{6}
\]
For \(z\in T\) this means \(\ell^a z\in\bigcap_j\ell^j M\) for some \(a\) depending on the element and the prime. In fact \(\ell^a z\in D_\ell=\bigcap_j\ell^j T\). The compact group \(B(K)\) has finite torsion by its open lattice. If \(\ell^e\) kills its \(\ell\)-primary torsion, take an \(\ell^{j+e}\)-th root of \(\ell^a z\) in \(M\) and multiply by \(\ell^e\). The result belongs to \(T\) and is an \(\ell^j\)-th root.

Two finiteness inputs are needed. First \(T[m]\) is finite for every positive \(m\) by Colliot-Th\'el\`ene, Sansuc and Soul\'e \cite[Corollaire~2]{CTSS}, since \(\CH_0(X)=\CH^2(X)\) on a surface. This includes powers of \(p\) as \(K\) has characteristic zero. Second, \(M\) is \(\ell\)-divisible for almost every prime by Saito--Sato \cite[Corollary~0.4]{SS}. Thus \(T\) is also \(\ell\)-divisible for almost every prime, using finiteness of the torsion of \(B(K)\).

\paragraph{A group argument without a uniform exponent.}

For fixed \(\ell\), every element of \(D_\ell\) has compatible successive \(\ell\)-th roots in \(T\). Indeed the sets of \(\ell^j\)-th roots are nonempty and finite, so the tree of successive roots has an infinite path. Every member of that path belongs to \(D_\ell\). Thus \(D_\ell\) is \(\ell\)-divisible.

The group \(G_\ell=T/D_\ell\) is \(\ell\)-primary torsion by (6). Also \(T[\ell^j]\) surjects onto \(G_\ell[\ell^j]\) since \(D_\ell\) is \(\ell\)-divisible. If \(G_\ell\) were infinite, it would have elements of arbitrarily large order. Its finite set of nonzero elements of order \(\ell\) would then include one having roots of arbitrarily large depth. Lifting this element to \(T\) and using divisibility of \(D_\ell\) puts the lift in every \(\ell^jT\), a contradiction. Hence \(G_\ell\) is finite.

Now \(\bigcap_\ell D_\ell\) has finite index since only finitely many primes contribute. It is divisible. Take an \(\ell\)-th root in \(D_\ell\). This root is in \(D_v\) for every other prime \(v\) because multiplication by \(\ell\) is injective on \(G_v\). The intersection therefore equals \(D(X)\). Divisible groups are injective in the category of abelian groups, so the extension splits.
\end{proof}

\paragraph{Scope.} This argument does not prove that all torsion in \(\CH_0\) is finite. Divisible groups themselves can have infinite torsion. The fixed-level torsion theorem in \cite{CTSS} is only needed in dimension two.

\section{Why bounded degree suffices}

\begin{proposition}[Bounded-degree criterion]\label{prop:criterion}
In arbitrary dimension \(T(X)/D(X)\) is torsion. If the classes of closed points of bounded degree generate \(\CH_0(X)\), this quotient is finite.
\end{proposition}
\begin{proof} Assume \(\dim X\ge2\), the cases of points and curves being immediate. Write \(B=\Alb_X\), \(D=D(X)\). Consider a finite list of smooth projective curves over finite extensions mapping to \(X\), viewed as \(K\)-schemes, together with finitely many closed points. In the sum of their images on zero-cycles, the elements belonging to \(T(X)\) have finite image in \(T(X)/D\).

Here a curve defined over a finite extension is required to be geometrically integral over that extension. Embed the disjoint union by its graph into \(X\times\PP^a\) for sufficiently large \(a\). A smooth geometrically integral complete intersection surface \(S\) contains it. At each cut in dimension \(j\ge3\), sufficiently positive sections vanishing along the union span the conormal at every point. Singularity at a specified curve point costs \(j-1>1\) conditions and at an isolated point costs \(j\). Bertini and connectedness as in Section~3 apply. Integral weak Lefschetz on \(H^1\) after base change to the complex numbers yields \(\Alb_S\simeq B\) by the projection. Indeed the integral Hodge structure in degree one determines the Albanese, and formation of the Albanese commutes with this field extension. The comparison is induced by projection, so the lift to \(S\) of a cycle of total degree zero with vanishing Albanese class has zero Albanese class as well. Thus the indicated cycles lift to \(T(S)\). The image of its divisible part lies in \(D\). Proposition~\ref{prop:surface} proves the assertion and, by taking one finite support at a time, the torsion assertion of Proposition~\ref{prop:criterion}.

Fix a smooth geometrically integral curve \(C_0\) cut out by ample sections on \(X\). Write \(M_0\) for the image of its degree-zero group. Its Jacobian surjects onto \(B\) by weak Lefschetz. A surjection of abelian varieties has open image on local points by the submersion theorem, hence finite index. Even without a rational point the degree-zero cycle classes of \(C_0\) contain a fixed multiple of \(J_{C_0}(K)\), by extension to a field with a point and transfer. It follows that \(\operatorname{alb}(M_0)\) has finite index in \(B(K)\).

Set \(Q=M(X)/(D+M_0)\). Every curve in the preceding argument has finite image of its degree-zero cycles in \(Q\). Indeed the Albanese image modulo \(\operatorname{alb}(M_0)\) is finite, and the remaining kernel is finite by adding \(C_0\) to the list. For a curve with a rational point over its field, this map from its local Jacobian is continuous to the discrete quotient since it kills an integer multiple, an open subgroup.

\paragraph{A consequence without a model.}

Already the finite-support assertion shows that every finitely generated subgroup of \(T(X)/D\) is finite. To see what remains, fix a field \(L\) finite over \(K\), and let its points on \(X\) vary. Each point is on many curves, and a priori the open kernel of the map from a Jacobian can vary with the curve. We next show that a finite set of transverse slices suffices for local constancy. No common choice of a neighborhood in all the Jacobians is needed.

Fix a finite extension \(L/K\) and \(P_0\in X(L)\). The function taking \(P\) to the pushforward of \([P]-[P_0]\) in \(Q\) is locally constant. We prove this on smooth geometrically integral projective subvarieties of \(X_L\) by induction, starting with the curve case just proved.

Near a point of a \(j\)-dimensional subvariety take transverse pencil coordinates \((s_1,\ldots,s_{j-1},t)\), with smooth geometrically integral projective curves for fixed \(s\) and smooth geometrically integral hypersurfaces for fixed \(t\) near zero. For fixed \(s\) let \(F(s,t)\in L^g\) be the relative logarithm of \([(s,t)]-[(s,0)]\) on that curve, in the common injectivity range of Section~1. Take a small compact \(t\)-disk on which the differences at \(s=0\) map to zero in \(Q\).

The \(\ZZ_p\)-span of \(F(0,t)\) on the disk is a full lattice \(\Lambda\) in \(L^g\). Boundedness gives containment in a lattice, and the independence argument of (3) gives full rank. Choose finitely many \(t_i\) spanning \(\Lambda\). For \(s\) sufficiently small all \(F(s,t)\) belong to \(\Lambda\) by compactness, and the chosen values still generate it by reduction modulo \(p\Lambda\). The value of the difference at \(t_i\) is the sum of its value at \(s=0\) and the two changes along \(t=t_i\) and \(t=0\), taken with opposite signs. By induction on the hypersurfaces \(t=t_i,0\), the selected differences still map to zero. Every difference on its own curve is a limit of integral combinations of these by the logarithm homeomorphism on the compact ball subgroup. Continuity on that curve proves local constancy.

Compactness gives finite image for each \(L\). Under bounded-degree generation only finitely many fields up to \(K\)-isomorphism are needed, by finiteness of extensions of local fields of fixed degree. The finitely many difference values generate a finite group by the assertion for a fixed finite list of supports together with \(C_0\). Combinations of total degree zero among the remaining finitely many base points have finite image for the same reason. Thus \(Q\) is finite. The kernel of \(T(X)/D\to Q\) is finite by the assertion for \(C_0\) alone. This proves both assertions.
\end{proof}

\paragraph{Two additional consequences.}

For each \(b\ge1\), consider the subgroup of cycles supported on points of degree at most \(b\), with vanishing degree and Albanese class. The preceding argument shows that its image in \(T(X)/D\) is finite. Every cycle has finite support, so these images exhaust \(T(X)/D\). In particular this quotient is countable.

Second, for a fixed prime \(\ell\), finiteness of \(\CH_0(X)/\ell\) suffices for finiteness of the \(\ell\)-primary part of \(T(X)/D\). To check this, \(M(X)/\ell\) injects into \(\CH_0(X)/\ell\) because the degree image is torsion-free. The kernel of \(T(X)/\ell\to M(X)/\ell\) comes from \(\operatorname{alb}(M(X))[\ell]\), a finite group. Passing to the quotient by \(D\) preserves finiteness modulo \(\ell\). Thus the \(\ell\)-primary part \(G\) of \(T(X)/D\) is a torsion group with \(G/\ell G\) finite.

Choose a finite subgroup \(H\) lifting a generating set modulo \(\ell\), and choose \(a\) with \(\ell^a H=0\). From \(G=H+\ell G\) we get \(\ell^aG=\ell^{a+1}G\). This subgroup is divisible since primes other than \(\ell\) act invertibly. It vanishes since \(T(X)/D\) has no nonzero divisible subgroup by injectivity of \(D\). Iterating \(G=H+\ell G\) now gives \(G=H\).

\section{A finite-field lemma with a modulus}

\begin{lemma}\label{lem:ray} Let \(Y\) be a smooth projective geometrically integral curve of genus \(g\) over \(\FF_Q\), and let \(E\) be an effective divisor of degree \(e\), possibly zero. If
\[
                        Q>100(g+e+1)^2,                             \tag{7}
\]
then every divisor away from \(E\) is equivalent to an integral combination of rational points away from \(E\), modulo principal divisors of functions congruent to 1 along \(E\).

\end{lemma}
\begin{proof}

Write \(U=Y-|E|\). The Weil bound gives \(o\in U(\FF_Q)\). The degree-zero group with modulus is the finite group of rational points of the generalized Jacobian \(J_E\) \cite[Chapters~V--VI]{Serre}. In the line bundle description one trivializes along \(E\). A rational section can be chosen to take the prescribed values there by approximation. For \(E=0\) use \(o\) to rigidify. Thus closed points \(v\) of \(U\) give generators \([v]-(\deg v)[o]\).

Suppose rational differences generate a proper subgroup. Choose a nontrivial character \(\chi\) of prime order \(m\) trivial on this subgroup. Pull back the Lang isogeny \(F_Q-1\) of \(J_E\), after quotienting its source by \(\ker\chi\), along \(y\mapsto [y]-[o]\). This gives an \'etale cyclic cover \(U'\to U\) of degree \(m\). At a closed point \(v\) of degree \(f\) the Frobenius value is \(\chi([v]-f[o])\), by summing the \(f\) successive Frobenius translates of the equation \(F_Q z-z=[y]-[o]\). In particular every rational point splits.

The cover is geometrically connected. A nontrivial Frobenius value exists by generation with all closed points, so the arithmetic monodromy is the whole prime order group. The fiber above \(o\) splits, excluding a nontrivial constant field extension.

For \(1\le j<m\) define
\[
 L_j(T)=\prod_{v\in |U|}
       (1-\chi([v]-(\deg v)[o])^j T^{\deg v})^{-1}.
\]
This is a polynomial of degree at most \(2g+e\). Indeed for \(a>2g+e-2\), effective divisors of degree \(a\) away from \(E\) are equally numerous in each degree-\(a\) ray class. For \(e>0\), count sections with fixed nonzero trivialization along \(E\). Riemann--Roch and the exact restriction sequence give \(Q^{a-e+1-g}\) choices. Distinct such sections have distinct zero divisors. For \(e=0\) count projective sections instead. Summing the nontrivial character over the classes gives zero in each such positive degree.

Euler factors give \(\prod_{j=1}^{m-1}L_j=Z(U',T)/Z(U,T)\), where \(Z\) denotes the zeta function. In the quotient for the projective smooth completions the two factors \((1-T)(1-QT)\) cancel. The omitted points add only roots of unity. By Weil's theorem every reciprocal root of each polynomial has absolute value \(\sqrt Q\) or 1. The linear coefficient of \(L_1\) is \(\#U(\FF_Q)\) since every rational point splits. Hence
\[
             Q+1-2g\sqrt Q-e\le\#U(\FF_Q)\le(2g+e)\sqrt Q ,
\]
contrary to (7). This also treats characters of order equal to the characteristic.
\end{proof}

\section{Regular charts over the original valuation ring}\label{sec:charts}

Let \(d=\dim X\ge2\). For a finite extension \(L/K\), write \(R_L\) for its ring of integers. A \emph{system of regular charts} for \(X\) consists of finitely many integral normal flat projective \(R\)-schemes \(W_j\) of relative dimension \(d\), with morphisms \((W_j)_K\to X\), having the following lifting property. For every finite extension \(L/K\) and every \(P\in X(L)\), there are an index \(j\) and a map \(\Spec R_L\to W_j\) whose generic point maps to \(P\) and whose closed point lies in the regular locus of \(W_j\). Only the centers of these lifts have to be regular. Any regular flat projective model gives such a system by the valuative criterion.

\paragraph{Arithmetic resolution (W).}
We use the following affine case of the Resolution project's theorem over the integers \cite{Wstatement,Wproof}.
\begin{quote}
Every integral affine scheme \(Y\) of finite type over \(\ZZ\) admits a proper birational morphism \(\widetilde Y\to Y\) with \(\widetilde Y\) integral and regular.
\end{quote}
The formal statement concerns a separated, quasi-compact, locally finite type morphism to \(\Spec\ZZ\). The conclusion requires regularity of all local rings and a birational identification over the target. The provided proof gives a dense open over which the full inverse image maps isomorphically. Equivalently, starting from an isomorphism on dense opens over \(Y\), one may remove the image of the complementary closed subset of the source. Its image is closed by properness and misses the generic point because the generic fiber of a birational map of integral schemes is a point. We use the arithmetic declaration, not an assertion of smoothness over \(\ZZ\).

\begin{proposition}\label{prop:charts}
Using \textup{(W)}, every \(X\) as above admits a system of regular charts.
\end{proposition}
\begin{proof}
Choose an integral flat projective model \(\XX\) by schematic closure. There is a number field and a finite place such that the local ring \(R_0\) of its ring of integers at this place has completion \(R\). Indeed one may approximate a separable defining polynomial of \(K/\QQ_p\) by a polynomial over \(\QQ\) and use Krasner's lemma. Choose the uniformizer \(\pi\) in \(R_0\). Both discrete valuation rings are excellent.

\paragraph{Algebraizing the completed chart.}
Cover the closed fiber by finitely many affine opens \(\Spec A\) of \(\XX\). For each such open the \(\pi\)-adic completion \(\widehat A\) is rig-smooth over \((R_0,(\pi))\) in the sense of \cite[Definition~88.4.1]{Rig}. To see this, write \(A=R[x_1,\ldots,x_N]/I\). The completed polynomial rings over \(R_0\) and \(R\) coincide. The completed naive cotangent complex is represented by the completion of
\[
                I/I^2\xrightarrow{\partial} A^{\oplus N}.
\]
After inverting \(\pi\), the map is a split injection with projective cokernel by smoothness of \(A[1/\pi]\) over \(K\). Clearing denominators in a left inverse and killing the remaining \(\pi\)-power torsion on a finite generating set gives a map \(s\) with \(s\partial=\pi^c\operatorname{id}\) for some \(c\). The same identity holds after completion. Since the term in degree zero is free, every homomorphism from the degree \(-1\) term into a module extends across \(\partial\) after multiplication by \(\pi^c\). Thus this one power kills the first Ext group for every coefficient module, as required.

By algebraization for rig-smooth algebras \cite[Proposition~88.6.3]{Alg}, there is a finite type \(R_0\)-algebra \(B\) with \(\widehat B\simeq\widehat A\). Put \(C=B\otimes_{R_0}R\). Its completion has the same description, since the rings of coefficients agree modulo each power of \(\pi\). Apply the approximation lemma \cite[Lemma~88.6.4]{Alg} over \(R\) to the map \(\widehat C\to\widehat A\). We obtain an \'etale \(A\)-algebra \(A'\), unchanged modulo \(\pi\), and a map \(C\to A'\) inducing the specified identification modulo \(\pi\). It induces an isomorphism on completions. Indeed, the two completions are \(\pi\)-torsion-free, so multiplication by \(\pi^i\) identifies their successive filtration quotients with their quotients modulo \(\pi\).

The map \(\Spec A'\to\Spec C\) is \'etale at each point of the closed fiber. The isomorphisms modulo \(\pi^i\) yield isomorphisms of the corresponding completed local rings, since every power of the maximal ideal contains a power of \(\pi\). Flatness descends from local completion, and the map on residue fields and cotangent spaces is an isomorphism. Both algebras have finite type over the Noetherian ring \(R\), so the map is of finite presentation. On its \'etale locus \(U\) we have two \'etale maps
\[
              \Spec A \longleftarrow U \longrightarrow \Spec C
\]
and the left map still induces an isomorphism on closed fibers.

\paragraph{Resolution and base change.}
Apply \textup{(W)} to each reduced irreducible component of \(\Spec B\) by first descending it to a ring of finite type over \(\ZZ\). Indeed, a finite type integral \(R_0\)-algebra is the localization of the subalgebra generated over the number ring by the same finite set of generators. Localization preserves properness, regularity and the birational identification. Base change the disjoint union of the resulting maps first to \(R\), then to \(U\). This gives a proper map \(V\to U\) with regular source. The completion map \(R_0\to R\) is regular by excellence. It remains regular after finite type base change \cite{Reg}, so regularity of the sources follows from flatness with regular fibers, then from \'etale base change.

The map is an isomorphism over a dense open of each component of \(U_K\). In fact \(U\) is reduced by \'etaleness over \(\Spec A\), and \(U\to\Spec B\) is flat. Its generic points map to generic points by going down. Above the disjoint dense isomorphism opens of the reduced components, away from their pairwise intersections, reduction does not change the pullback to \(U\). Retain the components of \(V\) meeting the isomorphism open on the generic fiber. These components are open and closed by regularity. The retained map is proper, and each retained component is flat over \(R\) of relative dimension \(d\).

\paragraph{Lifting without a field extension.}
Extend a point \(P\in X(L)\) to \(\XX(R_L)\) by properness. Any one of our affine opens containing the center contains the entire image. The unchanged special fiber and Hensel's lemma give a lift to \(U(R_L)\). Its generic point \(P'\in U_K(L)\) lifts to \(V_K(L)\) even if \(P'\) lies outside the isomorphism open. Indeed \(U_K\) is smooth. After base change to \(L\), choose formal coordinates at \(P'\). A nonzero function vanishing on the excluded set in this germ stays nonzero in the completion. Substituting \(x_i=a_i t\) with \(a_i\in L\) chosen off the zero locus of its first nonzero homogeneous part gives an \(L[[t]]\)-arc generically in the isomorphism open. Properness lifts the arc, and its closed point is the desired \(L\)-point. Properness over \(U\) extends the lift to \(R_L\).

Finally cover the retained components by finitely many affine opens meeting the special fiber, enough to contain every such center. Embed each open in an affine space over \(R\), take the closure of its graph in the corresponding projective space times \(\XX\), and normalize. Normalization is finite by excellence and leaves the regular open unchanged. The resulting \(W_j\) have the required property. In particular, when \(L=\kappa(P)\) for a closed point, the lifted generic point has residue field exactly \(L\), as this field both contains \(\kappa(P)\) and embeds over it into \(L\).
\end{proof}

\paragraph{The external theorem.}
The arithmetic theorem in the \texttt{AlgebraicGeometry} namespace has the following declaration name.
\begin{center}
\texttt{resolution\_of\_singularities\_over\_integers}
\end{center} References \cite{Wstatement,Wproof} identify the precise source revision. The comparison reports \cite{Lynch,Brasca} record checks of the declaration against the challenge statement and acceptance of the exported proof by Lean's standard kernel. We have checked the stated hypotheses for this application. We have not independently rerun that formal verification. The subsequent arguments are mathematical proofs from the chart property. They do not rely on the generated prose expositions accompanying the formal development \cite{Host}.

\section{A finite projection and a curve through a marked point}\label{sec:projection}

Fix one chart \(W=W_j\). Put \(\mathcal Y=W\times_R\PP^1_R\), of relative dimension \(b=d+1\), with a fixed projective embedding. We will use a finite linear projection to \(\PP^b_R\). Denote the degree of the embedded generic fiber by \(M\). Every finite linear projection below has degree \(M\), since it pulls back the hyperplane bundle to the chosen very ample bundle. All polynomial bounds below have constants depending only on this fixed chart and embedding.

Let \(P\) be a closed point of \(X\) of degree \(n\) with \(L=\kappa(P)\), lifted to a regular center as in Section~\ref{sec:charts}. Choose \(w\in R_L\) generating \(R_L\) as an \(R\)-algebra. Indeed
\(R_L/\pi R_L\simeq k_L[u]/(u^e)\), where \(e=e(L/K)\), by the maximal unramified subextension and an Eisenstein equation for a uniformizer. A residue field generator plus \(u\) generates this algebra, since raising to a sufficiently high \(|k_L|\)-power recovers the constant part. Lift and use Nakayama. Adding the coordinate \(w\) to the lift of \(P\) gives a closed immersion
\[
                          Z=\Spec R_L\ \longrightarrow\ \mathcal Y .
\]
It is a graph over a closed subscheme of the projective line. Its geometric closed fiber has length \(n\) and all its tangent spaces have dimension at most one.

\begin{proposition}\label{prop:cut} After any finite unramified extension of \(K\) with residue cardinality \(Q\) greater than a fixed polynomial in \(n\), there is a flat projective arithmetic surface \(S\) in \(\mathcal Y\) containing the entire base change of \(Z\). It is regular along \(Z\). It is finite flat of degree \(M\) over a smooth projective relative curve with geometrically integral fibers. Away from a set of geometric special-fiber points of cardinality bounded by a polynomial in \(n\), the reduced fiber is smooth, the total space is regular, and the full fiber is locally a multiple of the reduced curve. The degree of the reduced fiber is bounded by a polynomial in \(n\).
\end{proposition}
\begin{proof}
\textit{Choice of projection.} Work first over the algebraic closure of the residue field. The total space \(\mathcal Y\) is normal and excellent. The same holds after unramified base change. Geometric statements about fixed special components can be checked after a fixed finite unramified splitting extension. On the special fiber the non-Cohen--Macaulay locus of the total space \(\Sigma\) has dimension at most \(b-2\), by the depth condition \(S_2\), the dimension formula and openness. In detail, at points of codimension at most two in the total space, normality implies Cohen--Macaulayness. The non-Cohen--Macaulay locus of the total space thus has codimension at least three, and intersecting with the special fiber gives the asserted bound. It misses the marked points. The total singular locus, intersections of distinct reduced components and singular loci of the reduced components together form a closed set of dimension at most \(b-1\).

A general linear projection \(\phi\) to \(\PP^b\) has center disjoint from the special fiber. Its restriction is finite since the pulled-back hyperplane is ample. On each reduced component it has full differential rank generically, as can be imposed at one smooth point per component. At each marked point the tangent space of the special fiber has dimension at least \(b\). Ambient linear forms give all cotangent directions there, since the embedding is a closed immersion. Require rank \(b\) there, injectivity on the tangent of \(Z_k\), and distinct images of distinct geometric marked points. These are nonempty open requirements on linear maps. Also require the marked images to miss \(\phi(\Sigma)\). For a fixed marked point, coincidence with a different specified point costs \(b\) conditions, more than \(\dim\Sigma\). Hence this last avoidance is possible.

These projection choices are possible over the stated residue field. Failure of center avoidance is an incidence with a fixed projective variety in a fixed system. The derivative and separation tests are fixed-degree equations per chosen point or pair. Avoidance of \(\phi(\Sigma)\) uses a fixed-dimensional incidence for each of at most \(n\) points. All the closed exclusions lie on a nonzero polynomial of degree polynomial in \(n\), by the elementary bound below. Its coefficients may lie over the algebraic closure. A nonzero polynomial of total degree less than \(Q\) cannot vanish on the entire grid over \(\FF_Q\), by induction in the variables.

Lift the projection to the unramified valuation ring. For the rest of this construction write \(R,k\) for the extended ring and its residue field of cardinality \(Q\). Properness excludes base points of the lift, and ampleness again gives finiteness. The lift embeds \(Z\). On the special fiber this follows from separation of points and injectivity on each tangent space of the finite scheme, by Nakayama on its local rings. The cokernel of the map of structure sheaves for the finite restriction vanishes by Nakayama along the closed fiber and then by properness everywhere. Put \(Z'=\phi(Z)\).

\paragraph{The base curve.}

Take \(b-1\) degree-\(D\) hypersurfaces in \(\PP^b\) containing \(Z'_k\), where \(D=n+c\) for a sufficiently large fixed \(c\). Require a smooth intersection curve avoiding \(\phi(\Sigma)\). Require also that it meet only finitely often the images of the other exceptional sets above and of the rank-drop loci on the smooth parts of the reduced components.

Over the algebraic closure, forms of degree \(a-1\) interpolate every length-\(a\) subscheme of projective space. In an affine chart containing the scheme, the degree filtration of its coordinate algebra begins in dimension one and strictly increases until full since equality at a step gives stability under the coordinate generators. Apply this to the union of the base with a first infinitesimal neighborhood. Off the base all first jets are available, and at a marked point gradients span the annihilator of its tangent space of dimension at most one. Thus independent gradients can be imposed there. Elsewhere vanishing and dependent gradients cost \(b-1+2>b\) conditions. For a point of \(\phi(\Sigma)\), lying on the cut costs \(b-1\) independent conditions, more than the dimension of that image. For exceptional images of dimension at most \(b-1\), it suffices to avoid their intersection with one general hyperplane missing the finite base. This reduces the same count to a set of dimension at most \(b-2\) disjoint from the base. A positive-dimensional projective intersection could not miss that hyperplane.

\paragraph{Degree control.}

Here is the elementary bound used at both stages. On a fixed affine chart, impose a fixed number of equations of total degree \(O(D+1)\) in geometric point variables and free coefficient variables together. Successive affine B\'ezout bounds the sum of degrees of all components by a polynomial in \(D\), retaining components where an equation vanishes identically. This is independent of the number of coefficient variables. Projecting linearly cannot increase the degree of an image closure, by slicing the image and then its general fibers. Every proper image closure of degree \(e\) lies in a hypersurface of degree at most \(e\), by further general projection to one dimension above its own.

For the derivative tests use minors on affine charts. Point variables on the original special fiber can be kept to test membership in exceptional images, and a fixed number of inverse variables handles open conditions. For an incidence off the finite base retain only components meeting that open. Alternatively, rank failure of the cut can be tested everywhere since the independent-gradient condition is available at each marked point. Both the number of fixed charts and the number of exceptional sets are bounded. Multiplying the resulting nonzero exclusions proves the claimed polynomial estimate and hence existence over every sufficiently large residue extension.

Lift the equations to vanish on all of \(Z'\). Restriction to \(Z'\) is surjective by the interpolation bound on the closed fiber and Nakayama, since \(Z'\) is finite flat. Subtract \(\pi\) times a lift of the unwanted restriction divided by \(\pi\). One may still add arbitrary multiples of \(\pi\) from the integral kernel. These choices are Zariski dense in the generic linear system. Choose the generic intersection not to lie in the branch locus of the finite projection, proper in characteristic zero. The intersection \(\mathcal B\) is smooth over \(R\) by the relative Jacobian criterion along its special fiber and properness. Both fibers are geometrically connected by the Koszul resolution for a positive complete intersection of dimension one.

\paragraph{Why the pullback suffices.}

Take \(S=\phi^{-1}\mathcal B\). The projection \(\phi\) is flat at all points over \(\mathcal B_k\) by miracle flatness \cite{Miracle}. Indeed the target is regular, the source there is Cohen--Macaulay, and the map is finite with equal local dimensions by the dimension formula. Properness excludes any remaining nonflat locus over \(\mathcal B\). Thus \(S\) is finite flat of the fixed degree \(M\) over \(\mathcal B\). Its generic curve is reduced since it is generically \'etale over the integral base curve and flat.

At \(Z\) the rank \(b\) condition on the special tangent map makes the \(b-1\) pulled-back equations independent in the cotangent space of the regular total space. Thus \(S\) is regular at the closed points of \(Z\) and hence along \(Z\). In particular \(Z\) is an effective Cartier divisor, including after the unramified base change, when it is a disjoint union of regular horizontal primes.

Off the exceptional images, the same equations are independent on the unique smooth reduced component of the closed fiber through a point. Hence \(S\) is regular there, the reduced curve is smooth, and the uniformizer is locally a unit times \(u^{m_i}\) for a regular parameter \(u\), with \(m_i\) the original component multiplicity. The exceptional images meet the base curve in polynomially many geometric points by B\'ezout, and each has at most \(M\) preimages. The degree of the full special fiber is \(M D^{b-1}\), since the pulled-back hyperplane is the line bundle from our embedding. 
\end{proof}

\paragraph{A uniform bound on the components.} By finite flatness, every reduced component \(C_i\) of the special fiber dominates \(\mathcal B_k\). Write \(k_i\) for its field of constants, \(s_i=[k_i:k]\), and \(m_i\) for its generic multiplicity. Taking lengths over the generic point of the base curve gives
\[
   M=\sum_i m_i[\kappa(C_i):\kappa(\mathcal B_k)],\qquad
   [\kappa(C_i):\kappa(\mathcal B_k)]\ge [k_i:k]=s_i .
\]
The inequality follows because \(k\) is algebraically closed in \(\kappa(\mathcal B_k)\) and the extension \(k_i/k\) is separable. In particular \(m_i s_i\le M\), even for a reducible covering curve.

\section{Line bundles on the singular closed fiber}\label{sec:conductor}

Write \(F\) for the special fiber of \(S\), \(C=F_{\rm red}\) and \(\nu:\widetilde C\to C\) for normalization. We move a line bundle already defined on \(S\). In particular \(\OO_S(Z)\) exists by regularity at the marked points. We do not require extension of arbitrary generic divisors.

The components \(\widetilde C_i\) are smooth geometrically integral over their constant fields \(k_i\) of degrees \(s_i\) over \(\FF_Q\). Take a finite exceptional set \(B\) containing every point excluded in Proposition~\ref{prop:cut} and all singularities of \(C\). Its geometric size is polynomial in \(n\).

\paragraph{Bounds for the conductor.}

Put \(b_0=\deg C\). The sum of the geometric genera of the normalizations and
\[
            \delta=\dim_{\FF_Q} H^0(C,\nu_*\OO_{\widetilde C}/\OO_C)
\]
are bounded by a polynomial in \(b_0\). Over an algebraic closure a general projection of a reduced curve to the plane is finite birational to its image. A general center misses the curve, separates a general point on each component from all others by the secant count, and misses the tangent line there. The differential condition excludes inseparability. Finiteness follows from ampleness. The maps from the structure sheaf of the reduced plane image to the direct image of \(\OO_C\) and then to that of \(\OO_{\widetilde C}\) are injective with finite length cokernels. The normalization of the image is \(\widetilde C\), so the total discrepancy on the plane image dominates \(\delta\). The plane arithmetic genus formula bounds the sum in question by \((b_0-1)(b_0-2)/2\) plus the number of components. A line may be treated directly.

Take an effective divisor \(E\) on \(\widetilde C\) supported over \(B\) such that
\[
              \nu_*\OO_{\widetilde C}(-E)\subset\mathcal I_B\subset\OO_C.
\]
For example extend \(\mathcal I_B^{\delta+1}\) to the normalization and take its divisor. The \(\delta\)-th power annihilates the normalization cokernel by its length. The vanishing divisor of the pulled-back ideal of each geometric point has degree at most \(b_0\), by a general hyperplane through that point. Thus \(E\) has polynomial degree. Write \(E_i\) for its restriction.

\paragraph{The reduced curve.}

For each \(i\) take all \(k_i\)-points of \(\widetilde C_i\) outside \(E_i\). They give distinct smooth closed points \(x\) of \(C\) of degrees \(s_i\). Write \(T\) for their sum on \(C\). After increasing the fixed polynomial threshold for \(Q\), Lemma~\ref{lem:ray} applies on every normalized component, with \(Q\) replaced by \(|k_i|\). Their classes generate \(\Pic C\). Indeed trivialize a given line bundle near \(B\) using the semilocal ring there, adding a smooth point on each component missed by \(B\), and take a rational section agreeing with this trivialization there. The resulting divisor lies off \(B\). Move it on each normalization using Lemma~\ref{lem:ray}. Functions congruent to 1 along \(E\) descend to units near \(B\) by the displayed inclusion. Thus the relations hold on \(C\).

At a selected point \(x\) write \(\pi=\epsilon u^{m_i}\) locally on \(S\), with \(\epsilon\) a unit. Complete \(u\) to a regular system \(u,t\) at \(x\). The prime \(t=0\) has horizontal closure \(P_x\), finite flat over \(R\) of degree \(m_i s_i\). Indeed the closure is proper and quasi-finite, and a finite integral scheme over a henselian local ring has just one closed point. The degree follows by intersection length. This divisor is Cartier and restricts on \(C\) to \(x\). Every replacement of \(t\) by \(t+uv\) has the same properties.

\section{Correcting all thickenings with finitely many divisors}\label{sec:correction}

Let \(J\) be the image in \(\OO_F\) of the nilradical of the ambient special fiber \(\mathcal Y_k\). It has a fixed nilpotence bound \(h\) independent of the cuts and the residue extension, since \(k\) is perfect. Outside \(B\), \(J\) is generated by \(u\) in the local coordinates of Section~\ref{sec:conductor}. Put \(F_a=V(J^a)\) in \(F\). The map \(\Pic F_1\to\Pic C\) is an isomorphism since the discrepancy is nilpotent and supported on finitely many points. This follows by filtering the kernel of the sheaf map on units and using the vanishing of higher cohomology on a finite set.

For \(1\le a<h\) the kernel ideal \(M_a=J^a/J^{a+1}\) of the next step has square zero. Each \(M_a\), and \(M_0=\OO_{F_1}\), is generated by copies of \(\OO_{F_1}(-\ell_0)\) for a fixed \(\ell_0\). In fact the finitely many powers of the ambient nilradical are generated after a fixed twist. Restricting these generators and taking their images gives the assertion.

\paragraph{One simultaneous set of points.}

Let \(D_T\) be a sum of one movable \(P_x\) for each selected \(x\). Its restriction to \(C\) is always \(T\). We can require
\[
                         H^1(C,\OO_C(-\ell_0)(T))=0 .                    \tag{8}
\]
Indeed the pushforward of the pullback of this line bundle to the normalization twisted further by \(-E\) injects into it with finite cokernel. On each \(\widetilde C_i\) it suffices by duality that the number of selected \(k_i\)-points exceed
\(2g_i-2+\deg E_i+\ell_0\deg_{\!k_i}\OO(1)\), with \(g_i\) its genus. These quantities have polynomial bounds in \(n\). The Weil estimate supplies the points on increasing the polynomial threshold for \(Q\). There are only finitely many such increases and they are independent of the particular choices of cuts.

Equation (8) also holds on \(F_1\) by the finite discrepancy. The generation assertion and the vanishing of degree-two coherent cohomology on curves imply
\[
             H^1(F_1,M_a(D_T))=0\quad(0\le a<h),\qquad
             H^1(F,\OO_F(D_T))=0.                                  \tag{9}
\]
For the latter use the filtration by powers of \(J\).

\paragraph{The corrections.}

Start with a divisor expression matching a given line bundle on \(C\) and thus on \(F_1\). Add a movable copy of every \(P_x\) and subtract a fixed copy, making no initial change. For \(F_a\subset F_{a+1}\) any error is the image of \(H^1(M_a)\), by the units sequence. At each selected \(x\) the module \(M_a\) is zero or free of rank one on the smooth reduced curve. By (9) the simple principal parts \(c u^a/t\) with \(c\in\kappa(x)\) span the required group via the boundary for twisting by \(D_T\).

At \(x\) use the current parameter \(t\) of the movable copy. Replace it by \(t+c u^a\), using any local lift of \(c\). The ratio of local equations in the square-zero extension on the punctured neighborhood is \(1+c u^a/t\). It realizes the corresponding principal part up to sign on the new layer while preserving the previous divisor. The choices at different points are independent. Thus the line bundle is matched on \(F\) itself.

Next pass from \(jF\) to \((j+1)F\), for every \(j\ge1\). The kernel ideal identifies with \(\OO_F\) by multiplication by \(\pi^j\), by flatness. The last vanishing in (9) now allows all corrections using principal parts \(c/t\) with \(c\in\OO_{F,x}/(t)\), including nilpotents. Lift \(c\) locally and replace \(t\) by \(t+\pi^j c\). The parameter remains transverse to the reduced curve. These choices match the target at the new level and preserve the previous level.

\paragraph{Actual divisors.}

Only finitely many moving copies were used. For each one, the successive ideals on \(jF\) and the maps into the structure sheaf are compatible. Indeed each finite step came from a horizontal divisor finite flat over \(R\), so restriction of its ideal stays exact on every layer.

Grothendieck existence \cite[Theorem~30.27.1]{Stacks} algebraizes the ideals with their maps into \(\OO_S\). At a special point the compatible ideals are locally free of rank one with compatible local generators, since a generator lifts across each nilpotent step. The maps on completions are injective. Faithful flatness of completion and properness give invertibility of the ideals and injectivity everywhere. The resulting effective Cartier divisors cut the special fiber properly. The quotient is \(R\)-flat since the local equations are regular modulo \(\pi\). The divisors are finite by properness and their degrees remain \(m_i s_i\le M\).

The resulting line bundle and the original one are isomorphic on each \(jF\). Isomorphism sets there are finite, by coherent finiteness over the finite Artin base rings. The finite-branching tree of restrictions has an infinite path. Full faithfulness in Grothendieck existence algebraizes its compatible isomorphisms. We conclude that the restriction of the original bundle to the generic curve is represented by a finite integral sum of differences of horizontal divisors and the fixed initial terms, all of degree at most \(M\) individually.

\paragraph{Why singularities are allowed.} This argument uses regular parameters only at the selected points. The vanishing in (9) accounts also for classes coming from singular points. To see this, twisting the kernel sheaf by \(D_T\) produces a quotient supported on the selected points, and the boundary from the global sections of that quotient surjects onto the first cohomology of the kernel. At selected points the parameter \(t\) acts injectively on the kernel sheaf, and away from those points the twist is trivial. When applying the construction to \(\OO_S(Z)\) we needed the separate regularity assertion at the marked points of Proposition~\ref{prop:cut} to obtain the initial Cartier divisor.

\section{Descent in consecutive degrees}\label{sec:descent}

\begin{proposition}\label{prop:uniform}
A system of regular charts as in Section~\ref{sec:charts} implies that \(\CH_0(X)\) is generated in bounded degree, with a single bound valid over every finite unramified extension of the ground field.
\end{proposition}
\begin{proof}
Take \(M\) to be the maximum of the projection degrees over the finite list of charts, and take a polynomial \(f(n)\) with positive coefficients dominating all residue field thresholds in Sections~\ref{sec:projection}--\ref{sec:correction}. Choose \(n_0\) large enough that, for all \(n>n_0\) and \(s=\lfloor\sqrt n\rfloor\),
\[
                   q^s>f(n),\qquad M(s+1)<n.
\]
Such an \(n_0\) exists because \(q^{\lfloor\sqrt n\rfloor}\) eventually dominates every polynomial in \(n\).

Let \(P\) be a closed point of degree \(n>n_0\). Choose a lift in one of the charts and form \(Z\) as in Section~\ref{sec:projection}. For each \(j\in\{s,s+1\}\) let \(K_j/K\) be the unramified extension of degree \(j\). Apply Proposition~\ref{prop:cut} to the full base change of \(Z\). On the resulting arithmetic surface \(S\) apply Sections~\ref{sec:conductor}--\ref{sec:correction} to \(\OO_S(Z)\), where \(Z\) now denotes this base change. The relation on the proper generic curve is a relation of zero-cycles modulo rational equivalence. Indeed, apply the first Chern class of the line bundle to the fundamental cycle of the curve. This also works when the curve is reducible. Regularity along \(Z\) gives the usual coefficients at the marked points.

The generic curve maps to \(X_{K_j}\) by the projection to the chart. Push the relation to \(X_{K_j}\) and then to \(X\). Each horizontal summand on the right has total degree at most \(M\) over \(K_j\). Its image is supported on closed points of degree at most \(Mj\) over \(K\). The marked cycle pushes down to \(j[P]\), including when \(\kappa(P)\otimes_K K_j\) is a product of fields. The lift was taken over \(\kappa(P)\) itself. We have proved
\[
       j[P]\in\big\langle[z]\mid z\in X\text{ closed},\
                          [\kappa(z):K]\le Mj\big\rangle
                  \qquad (j=s,s+1).
\]
Subtracting the relation for \(s\) from that for \(s+1\) expresses \([P]\) integrally in terms of points of strictly smaller degree. Induction gives generation in degrees at most \(n_0\).

For uniformity let \(K'/K\) be finite unramified. Base change the same charts and embeddings. Normality and regularity at the lifted centers persist under this \'etale base change. The lifting property already includes points over every finite extension of \(K'\). If a chart splits, its components are disjoint and their degrees are bounded by the original degree. The geometric special fibers, bounds on the exceptional sets, nilpotence exponents and twists used to generate the relevant ideal powers may all be kept fixed. The initial residue cardinality can only increase. Thus the same \(n_0\) works.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:degree}]
For \(d\ge2\), combine Proposition~\ref{prop:charts} with Proposition~\ref{prop:uniform}. In dimension one choose an effective divisor of degree \(a>0\) over \(K\). Over any finite extension one can move the degree of a given divisor into \([g,g+a-1]\) by adding a multiple of this fixed divisor, where \(g\) is the genus. Riemann--Roch gives an effective representative of the resulting class. This proves uniform generation, since the fixed divisor itself has points of degrees at most \(a\). A geometrically integral smooth variety of dimension zero is a point.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Theorem~\ref{thm:degree} and Proposition~\ref{prop:criterion}, the group \(F_X=T(X)/D(X)\) is finite. The inclusion \(D(X)\subset T(X)\) splits because a divisible abelian group is injective. This proves the decomposition in every dimension.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mod}]
The group \(T(X)/mT(X)\) is finite by Theorem~\ref{thm:main}. For positive dimension, the image of \(M(X)\) in \(\Alb_X(K)\) has finite index by the curve argument of Section~5, taking \(X\) itself for a curve. It contains a multiple of an open \(\ZZ_p\)-lattice, hence has finite quotient modulo \(m\). The degree image in \(\ZZ\) is cyclic. Apply right exactness of reduction modulo \(m\) successively to the Albanese and degree sequences. The zero-dimensional case is immediate.
\end{proof}

\section{The divisibility conjecture for products of curves}

There is a separate question about division by the residue characteristic itself. In \cite[Conjecture~1.3]{GH}, \(K/\QQ_p\) is unramified and \(X=\prod_i C_i\) is a product of smooth projective geometrically integral curves, each with a \(K\)-point. The conjecture asks for \(T(X)=pT(X)\) if all Jacobians have good reduction, or if they all have split multiplicative reduction.

Theorem~\ref{thm:D} gives both counterexamples at two and settles the good reduction case at odd primes. Gazaki and Hiranouchi proved the split multiplicative case for odd primes \cite[Corollary~1.5(c)]{GH}. The unramified condition matters. The examples in \cite[Theorems~1.1 and~1.2]{Hir} involve rational full \(p\)-torsion on at least one elliptic curve at an odd prime. The Weil pairing then forces the field to contain \(\mu_p\), which excludes an unramified extension of \(\QQ_p\). We include the calculations at two because they distinguish divisibility of the entire kernel from the assertion that it is finite modulo divisibles.

\paragraph{Counterexamples at two.}

Over \(\QQ_2\) let \(E\) have equation \(y^2+xy=x^3+a x^2+b x\), with origin \(O\) at infinity. The quantities \(\Delta=b^2((1+4a)^2-64b)\) and \(c_4=(1+4a)^2-48b\) give the following examples.
\[
\begin{array}{cc|c|r|r|l}
a&b&P&\Delta&c_4&\text{reduction}\\ \hline
2&1&(-1,0)&17&33&\text{good}\\
0&6&(3/4,15/8)&-13788&-287&\text{split multiplicative}
\end{array}
\]
Both points satisfy the equations. In the second row the odd \(c_4\) implies minimality, and the node has tangent cone \(y(y+x)=0\) over \(\FF_2\).

On the generic elliptic curve,
\(\operatorname{div}(x)=2[(0,0)]-2[O]\), so taking a square root of \(x\) defines a class in \(H^1(E,\mu_2)\). Locally divide \(x\) by the square of an equation of the half divisor and take the square root of the resulting unit. At \(P\) the value is \(x(P)\) modulo squares. At \(O\) the value is 1 since \(x(-x/y)^2\) tends to 1.

Cup the two pullbacks to \(E\times E\) and take the Brauer image under \(\mu_2^{\otimes 2}\simeq\mu_2\). This gives a class killed by 2. The zero-cycle
\[
                     z=([P]-[O])\times([P]-[O])
\]
has degree and both projections zero, so \(z\in T(E\times E)\). Its evaluation against the Brauer class is the quaternion class \((x(P),x(P))\), because the other three corners give zero. Both values are nontrivial. Indeed the odd unit parts of \(x(P)\) are \(7,3\) modulo 8 respectively. For an odd 2-adic unit \(u\), the Hilbert sign of \((u,u)\) is \((-1)^{(u-1)/2}\), by the Hilbert symbol formula \cite[Chapter~III, \S1]{SerreArith}. The denominator \(4\) of \(3/4\) is a square.

Brauer evaluation descends to \(\CH_0\) by reciprocity on curves. Since the evaluating class is killed by two, it vanishes on \(2\CH_0\). Hence \(z\notin 2\CH_0(E\times E)\) in both examples. This is compatible with the finite summand in Theorem~\ref{thm:main}.

\section{Formal points at odd primes}

Assume now that \(p>2\) and \(K/\QQ_p\) is unramified. We may enlarge the residue field by an unramified extension of degree prime to \(p\) in proving divisibility of a given cycle. Both restriction and transfer preserve Albanese kernels and their composite is multiplication by the degree.

For two pointed curves \(C,D\) with smooth projective models of good reduction, write \(A,B\) for their Jacobians. We use the bilinear map
\[
     b:A(K)\times B(K)\longrightarrow T(C\times D)/pT(C\times D)
\]
given by exterior product of degree-zero divisors. Put \(A^i=\ker(A(R)\to A(R/p^i))\) using the abelian scheme, and likewise for \(B\).

For any abelian scheme here \(A^1/A^2=\Lie(A_k)(k)\) and \(A^2=pA^1\). Indeed, in integral formal coordinates with identity linear term, radial integration of invariant forms gives degree-\(m\) terms of the logarithm with denominators dividing \(m\). After substituting \(z=pw\) and dividing by \(p\), the nonlinear coefficients have valuations at least \(m-1-v_p(m)\), positive for \(m\ge2\) and tending to infinity. The resulting map is the identity plus a strict contraction. This proves the assertions by inversion and applies over every finite unramified extension.

\paragraph{A second difference.}

We claim \(b(A^1,B^1)=0\). Enlarge the residue field by degree prime to \(p\) so the tangent lines at rational points of each special curve span the Lie algebra of its Jacobian. A linear functional annihilating those lines would give a regular differential vanishing at more than \(2g-2\) points, by the Weil bound and Abel pullback. Thus it suffices to test tangent vectors \(u,v\) at rational points \(c,d\) with nonzero images, and we may enlarge the field again for each pair.

Take a smooth geometrically integral ample curve on the special surface through \((c,d)\) tangent to \((u,v)\). It exists over a sufficiently large residue extension of degree prime to \(p\), by Bertini with one prescribed first jet for a high projective embedding. The admissible coefficients contain an open in affine space, so the same grid argument as in Section~\ref{sec:projection} applies. Lift its defining hypersurface to get a smooth projective relative curve \(H\) in the product. Choose points \(R_0,R_+,R_-\) on \(H\) over \(R\) reducing to \((c,d)\). Choose them so that in local coordinates
\[
                 R_\pm-R_0\equiv \pm p(\widetilde u,\widetilde v)
                              \pmod{p^2},
\]
where the tildes are lifts of the tangent components. Such choices exist by smoothness because \((u,v)\) lies on the tangent line of \(H_k\).

The first tangent of \([R_+]+[R_-]-2[R_0]\) vanishes in the Jacobian of \(H\), putting it in \(J_H^2=pJ_H^1\). Push to the product and subtract the two axis projections, adding back degree times the base point. This homomorphism takes values in the Albanese kernel and sends a rational point to the exterior product of its two differences from the base points. Thus the projected second difference vanishes modulo \(pT\). The two coordinates in the Jacobians are \(a_0\pm a,b_0\pm b'\) modulo \(p\), with \(a,b'\) lifting the two tangent images. The sum of the two values, less twice the central value, is
\[
 b(a_0+a,b_0+b')+b(a_0-a,b_0-b')-2b(a_0,b_0)=2b(a,b').
\]
It follows that \(2b(a,b')=0\). As \(p\) is odd this forces \(b(a,b')=0\). The descent uses that restriction followed by transfer is multiplication by a unit modulo \(p\).

\section{From formal points to products}

Norms from finite unramified extensions are onto for \(A^1\) and \(A(K)\), and similarly for \(B\). On formal subgroups this follows from the logarithm and surjectivity of the integral trace. On the special fiber over an extension of degree \(m\) the norm is \(1+F+\cdots+F^{m-1}\), with \(F\) the original Frobenius. It is a surjective isogeny since its product with \(F-1\) is \(F^m-1\). A preimage of a fixed point is fixed by \(F^m\). Lift and correct the remaining formal difference.

For \(a\in A^1,\ b'\in B(K)\), make the reduction of \(b'\) divisible by \(p\) over a finite residue extension. This is possible by surjectivity of multiplication over the algebraic closure. Its restriction upstairs is a \(p\)-multiple plus a formal point. For the corresponding unramified extension \(L/K\), choose \(\widetilde a\in A^1(L)\) with \(a=N_{L/K}\widetilde a\). Here \(A^1(L)\) denotes the kernel of reduction after base change to \(L\). The projection formula gives
\[
 b_K(a,b')=\operatorname{cor}_{L/K}
       b_L(\widetilde a,\operatorname{res}_{L/K}b').
\]
Bilinearity and Section~13 now give \(b(a,b')=0\). This holds over every unramified extension. For arbitrary \(a,b'\) do the same with \(a\) made divisible on reduction and \(b'\) written as a norm. This proves \(b=0\). Neither norm step divides by the extension degree.

\begin{lemma}[Good reduction]\label{lem:good}
Suppose \(X\) has a smooth flat projective model \(\XX/R\) with geometrically integral fibers. There is a constant \(Q_0\) such that \(\CH_0(X_{K'})\) is generated by \(K'\)-rational points for every finite unramified extension \(K'/K\) of residue cardinality greater than \(Q_0\).
\end{lemma}

\begin{proof}
The assertion for dimension zero is immediate. In positive dimension write \(d=\dim X\). Theorem~\ref{thm:degree} gives a single bound \(b_X\) over all the extensions under consideration. In this application the bound follows from Proposition~\ref{prop:uniform} with \(W=\XX\) when \(d\ge2\), and from Riemann--Roch when \(d=1\). We need only move points of degrees \(n\le b_X\).

For such a point make the same marked finite flat subscheme \(Z\) of \(\XX\times_R\PP^1_R\) after base change, using a generator of the ring of integers as in Section~\ref{sec:projection}. Here we cut directly in the smooth ambient variety. A tuple of \(d\) hypersurfaces of sufficiently large fixed degree through \(Z_k\) cuts a smooth geometrically integral curve on the special fiber. To justify the uniformity, use degree \(n+c\), with \(c\) large and fixed, in a fixed embedding. At each geometric base point the gradients available on the smooth \((d+1)\)-fold have rank at least \(d\) because the tangent space of the base has dimension at most one. Away from the base, simultaneous vanishing and dependent gradients impose \(d+2\) conditions. The incidence degree estimate of Section~\ref{sec:projection} gives a uniform residue threshold since \(n\) is bounded. Geometric connectedness follows from the Koszul resolution and Serre duality with Serre vanishing on the fixed smooth fiber.

Lift the equations through \(Z\) by the same restriction and Nakayama argument as before. The intersection is smooth and projective over the valuation ring, with geometrically connected fibers. Its special fiber is one smooth component of multiplicity one, of uniformly bounded genus by adjunction. In Sections~\ref{sec:conductor}--\ref{sec:correction} take \(B=E=\varnothing\), \(J=0\) and \(\ell_0=0\). The ray class lemma and the vanishing of \(H^1(\OO_C(T))\) hold uniformly once the residue field is large. Every movable divisor has degree one. Applying the argument to \(\OO_S(Z)\) and pushing to \(X_{K'}\) expresses the marked point as a sum of rational point classes with integral coefficients. These finitely many degree thresholds give \(Q_0\).
\end{proof}

\paragraph{Good abelian varieties.}
Let \(A\) be an abelian variety of positive dimension with good reduction. Enlarge the unramified field by a degree prime to \(p\) so that Lemma~\ref{lem:good} applies. The zero-dimensional case is trivial.

Then \(T(A)\) is generated by \([a+b]-[a]-[b]+[0]\), since modulo these relations \(a\mapsto[a]-[0]\) is inverse to Albanese. Put \(0,a\) and \(0,b\) on two smooth curves in \(A\) with good reduction, after another unramified extension of degree prime to \(p\) if necessary. For distinct sections their union is finite flat of degree two. At a collision its special fiber has tangent dimension one since it has length two. The direct complete intersection construction in Lemma~\ref{lem:good} therefore applies on the abelian scheme itself with one fewer equation. In dimension one take \(A\) itself. Each generator is the pushforward by addition of the exterior product already considered. Its root stays in the kernel by functoriality. Transfer proves the assertion over \(K\).

\paragraph{Products with good Jacobians.}

For pointed curves \((C_i,o_i)\) use \(A=\prod J_i\) and the product \(j\) of Abel maps. On \(J_i\times C_i\) take the normalized Poincar\'e divisor plus \(J_i\times\{o_i\}\). Its action takes a point to the corresponding degree-one class. The exterior product of these correspondences is a left inverse of \(j_*\) on integral zero-cycles, and it preserves the Albanese map to \(A\). Both assertions follow on rational points over any finite extension by taking products of degree-one classes, then on closed points by transfer. Hence \(T(X)\) is a direct summand of \(T(A)\), proving Theorem~\ref{thm:D}.\hfill\qedsymbol

\end{document}